\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[textwidth=6.18in,textheight=8.83in,headheight=14pt,
            headsep=17pt,footskip=26pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Relative inradii in Banach spaces},
  pdfauthor={Yi Wang},
  pdfsubject={Weakly compact convex sets and symmetric Banach space balls},
  pdfkeywords={convex covering, relative inradius, affine plank problem, linear programming}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\zero}{\mathbf 0}
\newcommand{\words}{\mathcal S}
\newcommand{\Om}{\Omega}
\newcommand{\sub}[3]{#1[#2\gets #3]}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\intr}{int}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Relative inradii in Banach spaces\par}
  \smallskip
  {\large Yi Wang\par}
\end{center}
\begin{abstract}
Let \(K\) be a weakly compact convex set with at least two points in a
real Banach space. If countably many closed convex sets cover \(K\),
the sum of their translative \(K\)-inradii is at least one. We first
prove the finite-dimensional conjecture of Ambrus for finite covers
by arbitrary convex sets. Compactness then reduces the problem of
locating a translate to finitely many tests. For bounded closed
centrally symmetric \(K\) without weak compactness, we prove the
lower bound \(2\log(3/2)-1/3\). A cover of the unit ball of
\(\ell_1\) by two closed convex sets shows that no universal
lower bound in this class can exceed \(2/3\).
\end{abstract}

\section{Two covering inequalities}

Let \(X\) be a real Banach space. For a bounded convex set
\(K\subset X\) with at least two points, define
\[
 r_K(C)=\sup\{t\ge0:x+tK\subseteq C\text{ for some }x\in X\}
\]
when \(C\ne\varnothing\), and put \(r_K(\varnothing)=0\).
Translations of either set preserve the radius. Only positive
scalings and translations are used for nondegenerate copies.
We allow \(+\infty\) as a radius. Throughout, countable includes
finite, and closed means norm-closed unless specified otherwise.

\begin{theorem}[Weak compactness]\label{thm:weak}
If \(K\) is weakly compact and convex, with at least two points,
then every countable cover of \(K\) by closed convex sets \(C_i\)
satisfies
\[
                        \sum_i r_K(C_i)\ge1 .
\]
The constant is best possible.
\end{theorem}

In particular the theorem applies to every bounded closed convex
set with at least two points in a reflexive space. No interior or
symmetry assumption is needed.

\begin{theorem}[Central symmetry]\label{thm:sym}
Let \(\gamma\) be the infimum of \(\sum_i r_K(C_i)\) over all
real Banach spaces, all bounded closed centrally symmetric convex
sets \(K\) with at least two points, and all countable covers of
\(K\) by closed convex sets. Then
\[
            c:=2\log(3/2)-\tfrac13\ \le\ \gamma\ \le\ \tfrac23 .
\]
The same bounds hold if the infimum is restricted to finite covers.
\end{theorem}

Kadets~\cite{Kadets} proved the Hilbert space inequality for
inscribed balls and asked about general Banach spaces. To recover
his result from Theorem~\ref{thm:weak}, apply the theorem to each
closed ball contained in the covered body, rescale and take the
supremum of the ball radii. The upper bound in
Theorem~\ref{thm:sym} explains why the Hilbert space conclusion
fails for the usual ball of a general Banach space.

\paragraph{The finite-dimensional step.}
In \(\R^d\), \(d\ge1\), let \(K\) be a convex body, meaning a compact
convex set with nonempty interior. For closed pieces the finite covering inequality follows from Theorem~\ref{thm:weak}. We prove the full finite-dimensional statement directly, allowing nonclosed pieces, and use it to establish Theorem~\ref{thm:weak}. This is Conjecture~2 of Ambrus~\cite{Ambrus}.

\begin{theorem}[Ambrus's conjecture]\label{thm:main}
Let \(C_1,\ldots,C_n\) be convex sets in \(\R^d\). If there are vectors
\(x_1,\ldots,x_n\in\R^d\) such that
\[
 K\subseteq\bigcup_{i=1}^n (x_i+C_i),
 \qquad\text{then}\qquad
 \sum_{i=1}^n r_K(C_i)\ge 1 .
\]
\end{theorem}

The covering sets may overlap and need not be closed or bounded.
For planks the assertion gives Bang's affine plank inequality
\cite{Bang,Ball}. For general convex pieces, important special
cases include the partition results of Akopyan and
Karasev~\cite{AK}.

\paragraph{Proof strategy.}
The box integration argument for the affine plank problem in
\cite{Hexagon} uses two boundary inequalities for each plank.
For a polytope we use the dual multipliers of its inscribed-copy
linear program to balance all its facet inequalities. The resulting
product has factors of possibly different sizes. We give the
analytic and algebraic argument for this product below and pass to
general convex pieces by outer approximation.

Section~\ref{sec:compact} uses compactness twice, first to obtain a
finite-dimensional test body and then to pass to countable covers.
For Theorem~\ref{thm:sym} we construct a compact set on which
supporting functionals for a finite list of pieces retain a
controlled fraction of their maxima. We deal separately with the
remaining pieces by small translations in subspaces of finite
codimension.

\section{The finite-dimensional inequality}
\subsection{Affine functions from a linear program}\label{sec:lp}

For each \(1\le i\le n\) let \(S_i\) be a finite set of indices called
\emph{letters}, with a distinguished letter \(0\) and a nonempty set
\(S_i^*=S_i\setminus\{0\}\) of \emph{active} letters. The neutral letter
\(0\) will let us omit a constraint in a given coordinate.

\begin{proposition}[Finite families of affine functions]\label{prop:product}
Let \(p_i>0\) and let \(Y_{i,s}\colon\R^d\to\R\), \(s\in S_i\), be
affine functions satisfying
\begin{equation}\label{eq:identities}
 Y_{i,0}\equiv 1,\qquad
 \sum_{s\in S_i}Y_{i,s}\equiv0,\qquad
 \sum_{s\in S_i}\max_{z\in K}Y_{i,s}(z)=\frac{1}{p_i}.
\end{equation}
If for every \(z\in K\) there exists \(i\) with
\begin{equation}\label{eq:cover}
              Y_{i,s}(z)\le 0\qquad\text{for all }s\in S_i^*,
\end{equation}
then \(\sum_i p_i\ge 1\).
\end{proposition}

We first show how to realize these hypotheses. Translating \(K\) and
the entire cover together, we may suppose that \(0\in\intr K\).
Indeed, \(r_K(C)\) is invariant under independent translations of \(K\)
and \(C\). Write \(h_K(u)=\max_{z\in K}\ip{u}{z}\), which is strictly
positive for \(u\ne 0\) in this normalization.

\begin{lemma}[Dual certificate]\label{lem:dual}
Let \(P=\{z:\ip{u_s}{z}\le b_s,\ 1\le s\le m\}\) be a bounded
full-dimensional polytope, with \(u_s\ne0\). For \(r=r_K(P)\) there
are numbers \(a_s\ge0\) satisfying
\begin{equation}\label{eq:dual}
 \sum_s a_s u_s=0,\qquad
 \sum_s a_s h_K(u_s)=1,\qquad
 \sum_s a_s b_s=r .
\end{equation}
\end{lemma}

\begin{proof}
The inradius is the optimum of the linear program
\begin{equation}\label{eq:lp}
 \text{maximize } t
 \quad\text{subject to}\quad
 \ip{u_s}{x}+t h_K(u_s)\le b_s\ (1\le s\le m),\qquad t\ge0 .
\end{equation}
Indeed these constraints express \(x+tK\subseteq P\).
Small positive scales are feasible since \(P\) has interior and \(K\)
is bounded. All feasible pairs satisfy \(x\in P\) and
\(t\le\diam(P)/\diam(K)\), so compactness gives a maximizer \((x_*,r)\)
with \(r>0\). Multiplying the constraints by any nonnegative weights
satisfying the first two identities in~\eqref{eq:dual} gives the dual
bound \(t\le\sum_s a_s b_s\).

To see directly that this bound is attained, let \(I\) index the tight
constraints at \((x_*,r)\). At least one constraint is tight, since
otherwise \(r\) could be increased. We claim that
\(0\in\conv\{u_s:s\in I\}\). If not, the closest point \(w\) of this
convex hull to \(0\) satisfies
\(\ip{w}{u_s}\ge\|w\|^2>0\) for every \(s\in I\), by minimizing the
squared norm along the segment from \(w\) to \(u_s\). Replacing \(x_*\)
by \(x_*-\varepsilon w\) makes all tight constraints strict, and for
small \(\varepsilon>0\) the other finitely many stay strict. One could
then increase \(r\), a contradiction.

Choose convex weights \(\beta_s\) supported on \(I\) with
\(\sum_s\beta_s u_s=0\), and put
\(a_s=\beta_s/\sum_j\beta_j h_K(u_j)\).
The denominator is positive. The first two identities follow immediately,
and summing the tight equalities with these weights gives the third.
\end{proof}

\begin{proof}[Reduction of the polytope case to Proposition~\ref{prop:product}]
Suppose the sets \(P_i=x_i+C_i\) are full-dimensional polytopes.
Apply Lemma~\ref{lem:dual} to each \(P_i\), indexing its data by \(i,s\).
Put \(p_i=r_K(P_i)\) and \(S_i^*=\{s:a_{i,s}>0\}\), nonempty by
\eqref{eq:dual}. Adjoin the neutral letter and set
\begin{equation}\label{eq:letters}
 Y_{i,0}=1,\qquad
 Y_{i,s}(z)=\frac{a_{i,s}}{p_i}\bigl(\ip{u_{i,s}}{z}-b_{i,s}\bigr)
 \quad(s\in S_i^*).
\end{equation}
The first and third identities in~\eqref{eq:dual} give
\(\sum_{s\in S_i^*}Y_{i,s}(z)=-1\). Taking each maximum separately gives
\[
 \sum_{s\in S_i}\max_K Y_{i,s}
 =1+\frac{1}{p_i}\sum_{s\in S_i^*}a_{i,s}
             \bigl(h_K(u_{i,s})-b_{i,s}\bigr)
 =1+\frac{1-p_i}{p_i}=\frac1{p_i}.
\]
Every point of \(P_i\) satisfies all retained inequalities. Thus the
original cover gives~\eqref{eq:cover}, even when some defining
inequalities were discarded. Proposition~\ref{prop:product} applies.
\end{proof}

\subsection{Integrals over boxes}\label{sec:boxes}

We now prove Proposition~\ref{prop:product}. The construction follows
\cite[Sections 4--7]{Hexagon}. A \emph{word} is a point of
\(\words=\prod_{i=1}^n S_i\). Write \(\zero\) for the all-neutral
word and \(\Om=\prod_i S_i^*\) for the \emph{complete} words.
Given \(T>0\) and \(\sigma\in\words\), define
\begin{align*}
 H_\sigma(x)&=\max_{z\in K}\sum_{i=1}^n x_i Y_{i,\sigma_i}(z),
 &\rho_\sigma(x)&=\exp(-H_\sigma(x))\qquad(x\in\R^n),\\
 Q_\sigma&=\prod_{i=1}^n[0,T_i],
 &W_\sigma(T)&=\int_{Q_\sigma}\rho_\sigma(x)\dd x ,
\end{align*}
where \(T_i=T\) for \(\sigma_i\ne0\) and \(T_i=\infty\) otherwise,
with \([0,\infty)\) understood. The target estimate is
\begin{equation}\label{eq:target}
 1+\sum_{\omega\in\Om}\frac1{W_\omega(T)}
       \ \ge\ \frac1{\sum_i p_i}\qquad(T>0).
\end{equation}
Only the identities~\eqref{eq:identities} enter this estimate. We first
explain why the cover makes the extra sum on the left tend to zero.

Each \(H_\sigma\) is a maximum of linear forms, hence convex, subadditive
and positively homogeneous. For \(C=\max_{i,s}\max_{z\in K}|Y_{i,s}(z)|\)
we have \(|H_\sigma(x)-H_\sigma(y)|\le C\sum_i|x_i-y_i|\).
Also
\begin{equation}\label{eq:neutral}
 H_\sigma(x)=\sum_{i:\sigma_i=0}x_i+
            \max_{z\in K}\sum_{i:\sigma_i\ne0}x_iY_{i,\sigma_i}(z).
\end{equation}
Every neutral coordinate contributes a factor
\(\int_0^\infty e^{-s}\dd s=1\). Thus \(0<W_\sigma(T)<\infty\)
and \(W_\zero(T)=1\).

\begin{lemma}\label{lem:divergence}
Under~\eqref{eq:cover}, \(W_\omega(T)\to\infty\) as \(T\to\infty\)
for every \(\omega\in\Om\).
\end{lemma}

\begin{proof}
The set
\(E=\{(Y_{1,\omega_1}(z),\ldots,Y_{n,\omega_n}(z)):z\in K\}\)
is compact and convex since the map is affine. By~\eqref{eq:cover}
it misses the open positive orthant. We need a separating vector
\(q\ge0\) with \(\|q\|_\infty=1\) and
\(H_\omega(q)=\max_{y\in E}q\cdot y\le0\).

For completeness, let \(\varepsilon>0\) and minimize
\(\sum_i(\varepsilon-y_i)_+^2\) on \(E\), where \(s_+=\max(s,0)\).
At a minimizer \(y^*\) put \(b_i=(\varepsilon-y_i^*)_+\).
Then \(b\ne0\), and the derivative along each segment from \(y^*\)
to \(y\in E\) gives \(-2b\cdot(y-y^*)\ge0\). Consequently
\[
  b\cdot y\le b\cdot y^*\le\varepsilon\sum_i b_i .
\]
A limit point of \(b/\|b\|_\infty\) as \(\varepsilon\downarrow0\)
is the required \(q\).

Subadditivity gives \(H_\omega(x+kq)\le H_\omega(x)\) for \(k\ge0\).
For integers \(0\le k<\lfloor T\rfloor\), the cubes
\(kq+[0,1]^n\) lie in \([0,T]^n\) and have disjoint interiors,
since some coordinate of \(q\) is \(1\). Each carries at least the
integral over the first cube, so
\(W_\omega(T)\ge\lfloor T\rfloor W_\omega(1)\).
\end{proof}

\subsection{The inequality for a single box}\label{sec:face}

Fix \(T\) and a word, temporarily suppressing both in the notation.
For \(a\in\R^n\) with \(a_i<T_i\), let
\[
 Q(a)=\prod_i[a_i,T_i],\qquad F(a)=\int_{Q(a)}\rho(x)\dd x .
\]
Allowing negative \(a_i\) places \(0\) in the interior of the parameter
domain. Define \(J_i(a)\) and \(J_{ij}(a)\) to be the integrals of
\(\rho\) over the faces of \(Q(a)\) where \(x_i=a_i\) and where
\(x_i=a_i,\ x_j=a_j\), respectively, with \(i\ne j\).
We integrate in the free coordinates and use evaluation on a point.
Set
\[
 W=F(0),\quad A_i=J_i(0),\quad A_{ij}=J_{ij}(0),\qquad
 B_i=\int_{Q(0)\cap\{x_i=0\}}\rho(x)\,\partial_i^+H(x)\dd x_{\widehat i}.
\]
Here \(\partial_i^+ H(x)=\lim_{t\downarrow0}(H(x+te_i)-H(x))/t\)
exists by convexity, is measurable as a limit of continuous functions,
and has absolute value at most \(C\). All the integrals are finite by
\eqref{eq:neutral}, and \(A_i,A_{ij}>0\). The \(B_i\) may have either
sign. If \(\sigma_i=0\), then \(A_i=B_i=W\) and \(A_{ij}=A_j\).

\begin{lemma}\label{lem:log}
The function \(F\) is positive, continuously differentiable and
log-concave on its domain.
\end{lemma}

\begin{proof}
In an integrated neutral coordinate the factor is \(e^{-a_i}\), and
on a face fixing that coordinate it is again \(e^{-a_i}\). The
remaining integrals are over finite intervals with continuous
integrands. In particular \(F,J_i,J_{ij}\) are continuous, \(F>0\),
and the fundamental theorem of calculus gives
\begin{equation}\label{eq:partials}
 \partial_i F=-J_i,\qquad \partial_j J_i=-J_{ij}\quad(j\ne i).
\end{equation}

We include the needed case of Pr\'ekopa's marginal theorem~\cite{Prekopa}.
The neutral factors have affine logarithms, so it suffices to integrate
the active variables. Starting with the positive log-concave density
on those variables, integrate one coordinate at a time. More precisely,
if \(f(p,x)>0\) is continuous and log-concave on \(D\times\R\), where
\(D\) is convex, then
\[
             (p,\alpha)\longmapsto\int_\alpha^T f(p,x)\dd x
             \quad(\alpha<T)
\]
is continuous and log-concave. Here \(p\) collects both the previously
introduced lower limits and the remaining free variables.

To prove the assertion take two inputs \((p,\alpha),(q,\beta)\) and
denote their integrals by \(U,V\). For \(0\le s\le1\) define \(x(s),y(s)\)
by
\[
 \int_\alpha^{x(s)}f(p,x)\dd x=sU,\qquad
 \int_\beta^{y(s)}f(q,y)\dd y=sV .
\]
Positivity gives increasing differentiable functions with
\(x'=U/f(p,x)\), \(y'=V/f(q,y)\). For \(0<\theta<1\), put
\(p_\theta=(1-\theta)p+\theta q\) and \(w=(1-\theta)x+\theta y\).
Log-concavity and the weighted arithmetic--geometric mean inequality give
\[
 f(p_\theta,w)w'
 \ge f(p,x)^{1-\theta} f(q,y)^\theta
            (x')^{1-\theta}(y')^\theta
 = U^{1-\theta}V^\theta .
\]
As \(s\) runs from \(0\) to \(1\), \(w\) runs from
\((1-\theta)\alpha+\theta\beta\) to \(T\). Integration proves the
claim. Iterating it proves log-concavity of \(F\).
\end{proof}

\begin{lemma}[Face inequality]\label{lem:face}
For every \(v\in\R^n\),
\begin{equation}\label{eq:face}
   \frac{(\sum_i A_i v_i)^2}{W}
      \ \ge\ \sum_i B_i v_i^2+\sum_{i\ne j}A_{ij}v_iv_j ,
\end{equation}
where the second sum runs over ordered pairs.
\end{lemma}

\begin{proof}
Write \(J=(J_i)_i\), \(A=(A_i)_i\), and let \(M\) be the symmetric
matrix with \(M_{ii}=B_i\) and \(M_{ij}=A_{ij}\) for \(i\ne j\).
We first prove that for each fixed \(u\ge0\), as \(t\downarrow0\),
\begin{equation}\label{eq:expansion}
 F(tu)=W-tA\cdot u+o(t),\qquad J(tu)=A-tMu+o(t).
\end{equation}
The first formula follows from~\eqref{eq:partials}. For the second,
move the \(i\)-th face first, keeping the other limits fixed. On
\(x_i=0\) the difference quotient
\[
 \frac{\rho(x+tu_i e_i)-\rho(x)}{t}
    \longrightarrow -u_i\rho(x)\,\partial_i^+H(x)
\]
has absolute value at most \(Cu_i e^{Cu_i}\rho(x)\) for \(0<t\le1\),
by the Lipschitz bound on \(H\). Dominated convergence gives
\(J_i(tu_i e_i)=A_i-tu_iB_i+o(t)\). Next adjust all the other limits.
By~\eqref{eq:partials} and continuity,
\begin{align*}
 J_i(tu)-J_i(tu_i e_i)
 &=-\int_0^t\sum_{j\ne i}u_j
       J_{ij}\bigl(tu_i e_i+s(u-u_i e_i)\bigr)\dd s\\
 &=-t\sum_{j\ne i}u_j A_{ij}+o(t).
\end{align*}
This proves~\eqref{eq:expansion} without a second derivative of \(H\).

The function \(-\log F\) is convex by Lemma~\ref{lem:log}, and its
gradient \(G=J/F\) is monotone. Indeed, adding the supporting plane
inequalities at \(a\) and \(b\) gives
\((a-b)\cdot(G(a)-G(b))\ge0\). A signed direction \(v\) need not be
admissible in~\eqref{eq:expansion}. Write \(v=v^+-v^-\), where
\(v_i^\pm=(\pm v_i)_+\), and apply monotonicity to \(a=tv^+\), \(b=tv^-\).
After multiplying by \(F(a)F(b)/t>0\) we get
\[
 0\le v\cdot\bigl(F(b)J(a)-F(a)J(b)\bigr)
   =t\bigl((A\cdot v)^2-Wv^{\mathsf T}Mv\bigr)+o(t).
\]
Both expansions used here are along nonnegative directions. Dividing
by \(t\) and passing to the limit yields~\eqref{eq:face}.
\end{proof}

\subsection{Summation over the product}\label{sec:sum}

Restore the word \(\sigma\) in the notation, keeping \(T>0\) fixed.
Write \(\sub{\sigma}{i}{s}\) for the word obtained by replacing
\(\sigma_i\) by \(s\). The set of such words as \(s\) runs over \(S_i\)
is an \(i\)-\emph{line}. All its words have the same face \(x_i=0\)
with the same density there. By~\eqref{eq:neutral},
\begin{equation}\label{eq:common}
 A_i(\sigma)=W_{\sub{\sigma}{i}{0}},\qquad
 A_{ij}(\sigma)=W_{\sigma[i\gets0,j\gets0]} .
\end{equation}
In particular \(A_i(\zero)=1\), and \(A_{ij}\) is constant on each
two-dimensional slice in which only \(\sigma_i,\sigma_j\) vary.

\begin{lemma}\label{lem:line}
For every \(i\)-line \(\ell\),
\[
 \sum_{\sigma\in\ell}B_i(\sigma)\ge0,\qquad
 \sum_{\sigma\in\ell}B_i(\sigma)=\frac1{p_i}
           \quad\text{if }\zero\in\ell .
\]
\end{lemma}

\begin{proof}
Fix \(x\) on the common face. Choose a maximizer \(z_*\in K\) of
\(\sum_{j\ne i}x_j Y_{j,\sigma_j}(z)\). The same point maximizes
the defining expression for \(H_\sigma(x)\) for every \(\sigma\in\ell\).
For \(t>0\), using \(z_*\) as a competitor gives
\[
 H_\sigma(x+te_i)\ge H_\sigma(x)+tY_{i,\sigma_i}(z_*).
\]
Thus the sum of the right derivatives over the line is at least
\(\sum_{s\in S_i}Y_{i,s}(z_*)=0\). Multiplication by the common density
and integration give the first assertion. On the line through \(\zero\),
all other letters are neutral, so for \(x_i=0\) and \(t\ge0\),
\[
 H_\sigma(x+te_i)=\sum_{j\ne i}x_j+t\max_KY_{i,\sigma_i}.
\]
The common face has mass one. Summing \(B_i(\sigma)=\max_KY_{i,\sigma_i}\)
and using~\eqref{eq:identities} proves the second assertion.
\end{proof}

For any array \(g\colon\words\to\R\) define the line sums and their
weighted sum by
\[
 (D_i g)(\sigma)=\sum_{s\in S_i}g(\sub{\sigma}{i}{s}),\qquad
 (Lg)(\sigma)=\sum_i A_i(\sigma)(D_i g)(\sigma).
\]
The same array will supply all the directions used in~\eqref{eq:face}.

\begin{lemma}\label{lem:energy}
Every array \(g\) satisfies
\begin{equation}\label{eq:energy}
 \sum_{\sigma\in\words}\frac{(Lg)(\sigma)^2}{W_\sigma}
       \ \ge\ \sum_{i=1}^n\frac{(D_i g)(\zero)^2}{p_i}.
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{eq:face} at \(\sigma\) with \(v_i=(D_i g)(\sigma)\)
and sum over all words. For a fixed \(i\), \(D_i g\) is constant on
each \(i\)-line. Lemma~\ref{lem:line} makes the sum of the diagonal
terms on every such line nonnegative and gives exactly the \(i\)-th
term on the right of~\eqref{eq:energy} on the line through \(\zero\).

For fixed \(i\ne j\), hold the remaining letters fixed and denote the
entries of this slice by \(g_{st}\), \(s\in S_i,\ t\in S_j\).
By~\eqref{eq:common} the coefficient \(A_{ij}\) is a positive constant
on the slice. The sum of the products multiplying it is
\[
 \sum_{s,t}\left(\sum_{s'}g_{s't}\right)
            \left(\sum_{t'}g_{st'}\right)
  =\left(\sum_t\sum_{s'}g_{s't}\right)
   \left(\sum_s\sum_{t'}g_{st'}\right)
  =\left(\sum_{s,t}g_{st}\right)^2 .
\]
This is nonnegative for rectangular slices of any size. Dropping these
contributions yields~\eqref{eq:energy}.
\end{proof}

\begin{lemma}\label{lem:range}
There is an array \(g\) with \(Lg=b\), where
\[
 b(\sigma)=
 \begin{cases}
  1 & \sigma=\zero,\\
  (-1)^{n+1} & \sigma\in\Om,\\
  0 & \text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
With the usual inner product \(\ip{f}{g}=\sum_\sigma f(\sigma)g(\sigma)\),
grouping by lines gives
\[
 \ip{f}{Lg}
   =\sum_i\sum_{\ell\text{ an }i\text{-line}}
       A_i(\ell)\left(\sum_{\sigma\in\ell}f(\sigma)\right)
                 \left(\sum_{\sigma\in\ell}g(\sigma)\right).
\]
Here \(A_i(\ell)\) denotes the common value on the line. Thus \(L\)
is symmetric, and positivity of every \(A_i(\ell)\) shows, by taking
\(g=f\), that each \(f\in\ker L\) has all line sums zero. The converse
follows from the definition of \(L\).

For such an \(f\), an entry with a neutral \(i\)-th letter equals minus
the sum of the entries obtained by replacing it by each active letter
in \(S_i^*\). Apply this rule to \(f(\zero)\) in the order \(1,\ldots,n\).
Each complete word occurs once, giving
\[
               f(\zero)=(-1)^n\sum_{\omega\in\Om}f(\omega).
\]
Hence \(\ip{f}{b}=0\). Since \(\operatorname{im}L=(\ker L)^\perp\)
for a symmetric matrix, the required array exists.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:product}]
Take \(g\) from Lemma~\ref{lem:range} and put \(d_i=(D_i g)(\zero)\).
Since \(A_i(\zero)=1\), we have \(\sum_i d_i=(Lg)(\zero)=1\).
Using \(W_\zero=1\), Lemma~\ref{lem:energy} and Cauchy--Schwarz give
\[
  1+\sum_{\omega\in\Om}\frac1{W_\omega(T)}
    =\sum_{\sigma\in\words}\frac{b(\sigma)^2}{W_\sigma(T)}
    \ge\sum_i\frac{d_i^2}{p_i}
    \ge\frac{(\sum_i d_i)^2}{\sum_i p_i}
    =\frac1{\sum_i p_i}.
\]
This proves~\eqref{eq:target}. The array may depend on \(T\), but
it no longer occurs in the two outer expressions. Under~\eqref{eq:cover}
each of the finitely many reciprocal integrals tends to zero by
Lemma~\ref{lem:divergence}. Thus \(\sum_i p_i\ge1\).
\end{proof}

\subsection{Outer approximation}\label{sec:limit}

It remains to transfer the polytope case to the original sets. Write
\(B\) for the closed Euclidean unit ball. We continue to assume
\(0\in\intr K\).

\begin{lemma}\label{lem:approx}
For every nonempty convex set \(D\) one has \(r_K(\overline D)=r_K(D)\).
If \(D\) is also compact, there are bounded full-dimensional
polytopes \(P_m\) with
\[
 D\subseteq\intr P_m\subseteq P_m\subseteq D+m^{-1}B,\qquad
                 r_K(P_m)\longrightarrow r_K(D).
\]
\end{lemma}

\begin{proof}
If \(D\) has empty interior, it lies in a proper affine subspace,
since otherwise it contains a full-dimensional simplex. The same
subspace contains \(\overline D\), so both radii are zero. Otherwise
choose \(y\in\intr D\). For \(z\in\overline D\) and \(0<\delta<1\)
we have \((1-\delta)z+\delta y\in D\). Indeed, take \(z_j\in D\) with
\(z_j\to z\) and write
\[
 (1-\delta)z+\delta y
   =(1-\delta)z_j+\delta\left(y+\frac{1-\delta}{\delta}(z-z_j)\right).
\]
For large \(j\) the point in parentheses belongs to \(D\).
Contracting any \(x+tK\subseteq\overline D\) about \(y\) therefore
gives a copy of scale \((1-\delta)t\) in \(D\). Letting
\(\delta\downarrow0\) and using monotonicity gives the first assertion.

Now suppose \(D\) is compact. Fix a closed cube \(R\) with
\(D+B\subseteq\intr R\) and put \(\eta=1/m\). For each \(y\in R\)
with \(\dist(y,D)\ge\eta\) choose a nearest point \(z\in D\) and put
\(u=(y-z)/\|y-z\|\). Minimization along the segments in \(D\) starting
at \(z\) gives \(\ip{u}{z}=h_D(u)=\max_{w\in D}\ip{u}{w}\).
Thus the open half-space
\[
        \{w:\ip{u}{w}>h_D(u)+\eta/2\}
\]
contains \(y\) and misses \(D+(\eta/2)B\). The points of \(R\) at
distance at least \(\eta\) from \(D\) form a compact set. Choose a
finite subcover by these half-spaces and intersect their closed
complements with \(R\). The resulting polytope \(P_m\) contains
\(D+(\eta/2)B\) and lies in \(D+\eta B\).

By monotonicity \(r_m=r_K(P_m)\ge r_K(D)\). Choose \(x_m+r_mK\subseteq P_m\)
as in~\eqref{eq:lp}. The \(x_m\) lie in \(R\), and
\(r_m\le\diam(R)/\diam(K)\). On a subsequence realizing the upper
limit of the radii, pass to a further subsequence with \(x_m\to x\)
and \(r_m\to r\). For each \(z\in K\), the point \(x_m+r_mz\) has
distance at most \(1/m\) from \(D\), so \(x+rz\in D\). Hence
\(r\le r_K(D)\), proving convergence even when \(r_K(D)=0\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Put \(D_i=K\cap(x_i+C_i)\) and discard the empty intersections.
Their closures are compact convex sets covering \(K\). Apply
Lemma~\ref{lem:approx} to get outer polytopes \(P_{i,m}\) for
\(\overline{D_i}\). For each \(m\) they cover \(K\), so the polytope
case gives \(\sum_i r_K(P_{i,m})\ge1\). Taking the limit over the finite index set \(I=\{i:D_i\ne\varnothing\}\) gives
\[
 1\le\sum_{i\in I} r_K(\overline{D_i})
    =\sum_{i\in I} r_K(D_i)\le\sum_{i=1}^n r_K(C_i).
\]
Only radii of full-dimensional polytopes were used as divisors.
\end{proof}

\section{From finite tests to weak compactness}\label{sec:compact}

\begin{proof}[Proof of Theorem~\ref{thm:weak}]
Intersect each piece with \(K\) and write \(D_i=C_i\cap K\).
The sets \(D_i\) are weakly closed by Hahn--Banach and therefore
weakly compact. It suffices to prove the inequality for the \(D_i\).
Translate so that \(0\in K\), fix \(u\in K\setminus\{0\}\), and discard
empty pieces. Each radius is at most one by applying a continuous
linear functional nonconstant on \(K\) and comparing interval lengths.

First consider finitely many pieces. Choose \(s_i>r_K(D_i)\).
The weakly closed sets
\[
                  \{x\in D_i:x+s_i z\in D_i\},\qquad z\in K,
\]
have empty intersection. Weak compactness of \(D_i\) gives a finite set
\(F_i\subset K\) of tests already having empty intersection. Put
\[
             P=\conv\bigl(\{0,u\}\cup\textstyle\bigcup_i F_i\bigr).
\]
In its finite-dimensional span \(P\) is a convex body. No translate
of \(s_iP\) lies in \(D_i\), since its center would belong to \(D_i\)
and pass all the tests in \(F_i\). A larger copy would contain such
a copy, as \(0\in P\). Apply Theorem~\ref{thm:main} in this span to
the cover \(D_i\cap P\) of \(P\). We obtain
\(1\le\sum_i r_P(D_i\cap P)\le\sum_i s_i\), as required.

For countably many pieces fix \(\varepsilon>0\) and set \(s_i=r_K(D_i)+\varepsilon 2^{-i}\).
For each weakly closed convex neighborhood \(U\) of zero put
\(D_i(U)=K\cap(D_i+U)\). This is weakly compact since the sum of a compact
set and a closed set is closed. As \(U\) shrinks these sets decrease
to \(D_i\), by weak closedness of \(D_i\). Here and below in this proof, neighborhoods and interiors refer to the weak topology.
For some \(U_i\) we must have \(r_K(D_i(U_i))\le s_i\).
Indeed, otherwise the nonempty compact sets
\[
                   \{x\in K:x+s_iK\subseteq D_i(U)\}
\]
would have the finite intersection property by taking intersections
of neighborhoods. A common point would give a copy of \(s_iK\) in
\(D_i\). The relatively open sets \(K\cap(D_i+\intr U_i)\) cover \(K\).
Take a finite subcover and apply the finite case to the corresponding
\(D_i(U_i)\). This gives \(1\le\sum_i r_K(D_i)+\varepsilon\).

Letting \(\varepsilon\downarrow0\) proves the bound. Equality holds
for the cover consisting of \(K\) itself, since \(r_K(K)=1\).
\end{proof}

\section{Symmetric sets and the upper bound}\label{sec:ball}

Translate \(K\) so that \(K=-K\). On \(Y=\operatorname{span}K\)
use the norm
\[
                 \|x\|_K=\inf\{s>0:x\in sK\}.
\]
Convexity and symmetry give a seminorm, boundedness gives
definiteness and continuity of the inclusion \(Y\to X\), and
closedness gives \(K\) as the unit ball. This norm is complete.
Indeed a Cauchy sequence converges in \(X\) to some \(y\). For
each \(\delta>0\), all sufficiently late terms \(x_j\) satisfy
\(y-x_j\in\delta K\) by closedness. Thus \(y\in Y\) and convergence
holds in the new norm. The intersections \(C_i\cap K\) remain
closed in this norm. Every center of a copy in such an intersection
belongs to \(Y\), since \(0\in K\). Consequently it suffices to
work with unit balls, including when \(K\) has empty interior in \(X\).

For the upper bound take \(B=B_{\ell_1}\) in real \(\ell_1\).
Write \(p_j(x)=\sum_{k\ge j}x_k\) and set
\[
              A=B\cap\bigcap_{j\ge1}\{p_j\le1/3\},\qquad D=-A .
\]
These sets are closed and convex. If \(x\in B\) misses both,
we have \(p_i(x)>1/3\) and \(p_j(x)<-1/3\). For \(i<j\) this gives
\[
             \|x\|_1\ge |p_i(x)-p_j(x)|+|p_j(x)|>1 .
\]
For \(j<i\) apply the same argument to \(-x\). Hence \(A,D\)
cover \(B\). Clearly \(B/3\subset A\). If \(x+tB\subset A\),
then \(p_j(x)+t\le1/3\) by testing \(x+te_j\). Letting \(j\)
tend to infinity shows \(t\le1/3\). Thus both radii are \(1/3\).

In fact two pieces always have sum at least \(2/3\). If their
radii are \(a,b\) and \(a<1\), separate a point of \(sB\) outside
the first piece from that piece by a norm-one functional \(f\),
where \(a<s<1\). The second piece contains \(B\cap\{f\ge s\}\).
For \(0<t<(1-s)/2\) choose \(u\in B\) with \((1-t)f(u)-t>s\).
Then \((1-t)u+tB\) lies in the cap. Thus \(a+2b\ge1\),
also immediate for \(a\ge1\). Interchanging the pieces and
adding proves the assertion. Empty pieces are harmless.

\section{Simultaneous tests for finitely many pieces}\label{sec:tests}

For the lower bound put \(K=B_X\) in a nonzero Banach space.
Discard empty intersections and clip the pieces to \(K\).
For a nonempty closed convex \(C\subseteq K\) put
\(r=r_K(C)\) and \(b(f)=\sup_C f\) for \(f\in X^*\) of norm one.
We first record the analogue of the finite dual certificate.
There is a net of finitely supported probability laws on the dual unit sphere with
\begin{equation}\label{eq:dualnet}
      \mathbb E f\longrightarrow0\ \text{weak-star},\qquad
         \limsup\mathbb E b(f)\le r .
\end{equation}
Indeed \((0,r)\) lies in the weak-star times usual closed convex hull of
\[
              \{(f,b(f)+u):\|f\|=1,\ u\ge0\}.
\]
Otherwise strict separation gives \(x\in X,\ \beta\ge0\) and
\(\varepsilon>0\) with \(f(x)+\beta b(f)\ge\beta r+\varepsilon\)
for all such \(f\). Using both signs shows \(\beta>0\). The supporting
half-space description of \(C\) then puts the copy
\(-x/\beta+(r+\varepsilon/\beta)K\) in \(C\), impossible.
This proves \eqref{eq:dualnet}.

\begin{lemma}\label{lem:test}
Fix nonempty closed convex \(C_1,\ldots,C_n\subseteq K\).
Write \(r_i=r_K(C_i)\), \(b_i(f)=\sup_{C_i}f\).
Given a norm-compact \(J\subseteq K\) and \(\varepsilon>0\),
there exist a nonempty finite set \(V\subseteq K\) and finite
probability laws \(\nu_i\) on norm-one functionals such that
for \(G_i=\mathbb E_{\nu_i}f\),
\begin{align}
  \mathbb E_{\nu_i} b_i(f)&\le r_i+\varepsilon,\qquad
  \mathbb E_{\nu_i}\max_{v\in V} f(v)\ge c-\varepsilon,
       \label{eq:peaks}\\
             |G_i(x)|&\le\varepsilon\qquad (x\in V\cup J).
       \label{eq:center}
\end{align}
Here \(c=2\log(3/2)-1/3\).
\end{lemma}

\begin{proof}
We choose successive finite distributions for each piece.
The mean of each new distribution is small on the points chosen
earlier. To control the earlier means on new points we record
their joint values in finitely many cells. Two choices of a
point in each cell will give the two terms in a maximum whose
integral is \(c\).

Write \(W=B_{X^{**}}\), the weak-star closure of \(K\) by
Goldstine's theorem. We write \(f(z)=z(f)\) for \(z\in W\)
and \(h_K(f)=\sup_K f=\|f\|\).
\paragraph{Limiting distributions.}
For each label \(i\), take the net of finite distributions from
\eqref{eq:dualnet}, attaching to each \(f\) a point \(y\in K\)
with \(f(y)\to1\) uniformly over the distribution, by using a
further index tending to zero for the error. Pass to a subnet on
which the joint laws of \((f,y)\) converge against continuous
functions to a Radon probability \(\mu_i\) on
\[
                \{l\in X^*: h_K(l)\le1\}\times W
\]
with the two weak-star topologies. This uses compactness and the
Riesz representation theorem. Write \(\mu=n^{-1}\sum_i\mu_i\).
We use \((l,z)\) for the variables of these limiting laws.
In particular the argument does not assume joint continuity of
\(z(l)\).

For each label \(i\) regard the mean \(g=\mathbb E f\) of a finite
distribution as the function \((l,z)\mapsto z(g)\) in \(L_2(\mu)\).
After passing to a further subnet and taking finite convex
combinations on tails we may assume these functions converge
in \(L_2(\mu)\) to \(m_i\). Indeed a bounded net has a weakly
convergent subnet in this Hilbert space and the weak limit belongs
to the norm-closed convex hull of each tail. Mixing the associated
finite laws preserves all previous limits and upper bounds, in
particular \(g\to0\) weak-star on \(X\). We may take
\(-1\le m_i\le1\) almost everywhere.

\paragraph{Preparations for the layers.}
Fix a small \(\delta>0\) and an integer \(N\).
There is a nonempty finite \(A\subset K\) with
\[
           h_K(l)-\max_A l\le\delta
\]
outside a set of \(\mu\)-measure less than \(\delta\).
Indeed for the finitely many positive multiples \(s\) of \(\delta\)
up to one, take compact subsets of the open sets
\(\{h_K(l)>s\}\) losing in total less than \(\delta\) in measure,
and cover each compact subset by finitely many sets \(\{l(x)>s\}\)
with \(x\in K\). Include zero in \(A\).

Partition the range \([-1,1]^n\) of \(m=(m_1,\ldots,m_n)\)
into finitely many Borel cells of coordinate diameters at most
\(\delta\). For each non-null inverse image \(E_q\) fix a vector
\(v_q\) in the cell and let
\[
               w_q=\mu(E_q)^{-1}\int_{E_q} z\,d\mu\in W .
\]
This integral is defined on each member of \(X^*\), and belongs
to \(W\) by separation. Write \(v_{qi}\) for the coordinates of \(v_q\).
Choose \(\eta>0\) such that
\(nN\eta^2/\delta^2<\delta\) and
\(\eta<\delta\min_q\sqrt{\mu(E_q)}\).

\paragraph{Selection.}
Select \(N\) successive layers of finite laws, one law per label
in each layer, writing \(g_{ik}\) for the mean for label \(i\) in
layer \(k\). Require throughout
\[
 \|z(g_{ik})-m_i\|_{L_2(\mu)}<\eta,\quad
 \mathbb E b_i(f)\le r_i+\delta,\quad f(y)>1-\delta .
\]
The last inequality is required at every atom. In particular
\[
                   |w_q(g_{ik})-v_{qi}|<2\delta
\]
by Cauchy--Schwarz. Require also \(|g_{ik}|<\delta\) on \(J\cup A\),
on all earlier atoms' points \(y\), and on the points \(u_{qh}\)
described below for \(h\le k\). This is possible by weak-star
convergence to zero and uniform boundedness, using compactness of \(J\).

Before choosing layer \(k\), choose \(u_{qk}\in K\) with
\[
         |g_{ih}(u_{qk})-v_{qi}|<3\delta
                                 \quad(i\le n,\ h<k)
\]
by weak-star approximation of \(w_q\). We may require that all
but \(3n\delta\) of the mass in each law of layer \(k\) satisfies,
for some \(q\),
\begin{equation}\label{eq:match}
 |g_{ih}(y)-v_{qi}|<3\delta\quad(i\le n,\ h<k),\qquad
                 f(u_{qk})<\max_A f+2\delta .
\end{equation}
Indeed this is an open condition on the product space. In the
limiting law \(\mu\), outside a set of measure less than \(2\delta\),
the bound for \(A\) holds and all earlier \(z(g_{ih})\) are within
\(\delta\) of \(m_i\), by Chebyshev's inequality and the choice
of \(\eta\). Taking \(q\) with \((l,z)\in E_q\) gives the open
condition there. Each \(\mu_i\) has exceptional mass below
\(2n\delta\). Approximation from below on open sets by continuous
functions now gives the desired selection. All choices at this step
involve only the earlier layers and the fixed limiting data.

\paragraph{Two test points for each good atom.}
Use the equal mixture of the \(N\) laws of each label as \(\nu_i\),
so \(G_i=N^{-1}\sum_h g_{ih}\). For an atom satisfying
\eqref{eq:match} put \(t=(k-1)/N\), and choose \(a\in A\)
maximizing \(f\) there. In \(W\) form the two points
\[
           x_1=\frac{y-tw_q}{1+t},\qquad
           x_2=\frac{y-u_{qk}+a}{3}.
\]
Both belong to \(W\) by symmetry and convexity. We have
\[
  f(x_1)\ge\frac{1-t-\delta}{1+t},\qquad
  f(x_2)\ge\frac{1-3\delta}{3}.
\]
For every \(i\), both \(G_i(y)\) and \(G_i(u_{qk})\) differ from
\(t v_{qi}\) by at most \(4\delta+1/N\), by the earlier-layer
bounds, the later smallness conditions and the single current term.
Also \(|G_i(w_q)-v_{qi}|\le2\delta\). Consequently
\(|G_i(x_j)|\le10\delta+2/N\) for \(j=1,2\).
Approximate these points by points of \(K\) on the finitely many
functionals \(G_i,f\) to accuracy \(\delta\), and include the
approximations and zero in \(V\).

The exceptional atoms have \(\max_V f\ge0\). Thus, taking \(N\)
large and then \(\delta\) small, the average of \(\max_V f\) for
each label is bounded below up to arbitrarily small error by
\[
  \int_0^1\max\left\{\frac{1-t}{1+t},\frac1{3}\right\}\,dt
        =\int_0^{1/2}\frac{1-t}{1+t}\,dt+\frac16
        =c .
\]
This proves \eqref{eq:peaks} and \eqref{eq:center}.
\end{proof}

\section{The countable lower bound}\label{sec:tail}

For a finite cover, the preceding lemma already lets us use
Theorem~\ref{thm:weak} on a compact convex hull. A countable cover
requires control of the pieces beyond any given finite list.
The next alternative separates the pieces that can be tested by
finitely many inequalities from those that can be avoided by a
small translation. Its second condition concerns balls in subspaces
of finite codimension, as in the essential inradius of Raja~\cite{Raja}.

\begin{lemma}\label{lem:tail}
Let \(C\subseteq K=B_X\) be nonempty, closed and convex.
For \(u>3r_K(C)\) at least one of the following holds.
\begin{enumerate}
\item There is a finite intersection \(P\) of closed half-spaces
containing \(C\) with \(r_K(P)<u\).
\item There is a \(\delta>0\) such that for every \(x\in X\)
and every closed linear subspace \(Y\subseteq X\) of finite
codimension there is \(v\in u(K\cap Y)\) with
\(\dist(x+v,C)>\delta\).
\end{enumerate}
\end{lemma}

\begin{proof}
Write \(r=r_K(C)\) and suppose the second assertion fails.
Choose \(\delta>0\) so small that \(1-2((r+\delta)/u+\delta)>r/u\).
There exist \(x,Y\) as above with
\(x+u(K\cap Y)\subseteq\overline{C+\delta K}\).
Set \(F=Y^\perp\). Hahn--Banach extension of \(f|_Y\) gives
\[
 d(f)=\min_{g\in F}\|f-g\|=\sup_{K\cap Y} f,\qquad
                f(x)+u d(f)\le b(f)+\delta .
\]
Consequently \(\limsup\mathbb E d(f)\le(r+\delta)/u\) along
the net in \eqref{eq:dualnet}. The minimizers have norm at most
two. A finite net in \(2B_F\) therefore lets us assign to each
\(f\) a \(g_k\in F\) from a fixed finite list, with
\(\|f-g_k\|\le d(f)+\delta\).
Let \(E_k\) denote the event that the assigned point is \(g_k\).
Pass to a subnet along which
\[
 (\mathbb P(E_k),\mathbb E[{\bf1}_{E_k}f],\mathbb E[{\bf1}_{E_k}b(f)],
       \mathbb E[{\bf1}_{E_k}\|f-g_k\|])
        \longrightarrow (\lambda_k,l_k,b_k,d_k)
\]
for every \(k\), using weak-star compactness for the second entry.
Then \(\sum_k l_k=0,\ \sum_k b_k\le r\), and \(l_k\le b_k\) on \(C\).
Moreover \(\|l_k-\lambda_k g_k\|\le d_k\) by lower semicontinuity,
and \(\lambda_k \|g_k\|\ge\lambda_k-d_k\) since \(\|f\|=1\). Hence
\[
 \sum_k\|l_k\|\ge1-2\sum_k d_k
    \ge1-2((r+\delta)/u+\delta)>r/u .
\]
Let \(P\) be the intersection of the half-spaces \(l_k\le b_k\),
omitting vacuous inequalities. For \(y+sK\subset P\), summing
the inequalities gives \(s\sum_k\|l_k\|\le r\). This proves
\(r_K(P)<u\), also when \(r=0\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sym}]
Suppose \(\sum_i r_i<c\). By summability we can choose a finite
initial list of length \(n\) and numbers \(u_i>3r_i\) for the
remaining pieces such that
\[
                   \sum_{i\le n} r_i/c+\sum_{i>n}u_i<1 .
\]
For a finite cover take all the pieces in the initial list.
Apply Lemma~\ref{lem:tail} to each remaining piece. Reindex
the resulting polyhedra as \(P_j\) and the pieces of the second
kind as \(D_k\), with corresponding bounds \(u_k,\delta_k\)
for the latter. Choose \(t\) with
\[
        \sum_{i\le n} r_i/c+\sum_j r_K(P_j)<t<1-\sum_k u_k .
\]

\paragraph{A compact set of tests.}
Choose \(0<\theta_j<1\), tending to zero for an infinite list,
with \(\sum_j r_K(P_j)/\theta_j<t-\sum_{i\le n}r_i/c\).
Indeed one may start the weights \(1/\theta_j\) just above one
and add one on successive tails whose sums are below
\(\xi 2^{-k}\) for sufficiently small \(\xi>0\).
For each nonzero normal \(f\) defining \(P_j\) take a point
of \(\sqrt{\theta_j}K\) at which \(f\ge\theta_j\|f\|\).
Let \(J\) be the closed convex hull of all these points, zero
and one nonzero point of \(K\). The generators are totally bounded.
Finite nets and their convex hulls show that \(J\) is totally
bounded, hence norm compact. If \(y+sJ\subset P_j\), testing
the normals gives \(y+s\theta_j K\subset P_j\).
Thus \(\sum_{i\le n}r_i/c+\sum_j r_J(P_j)<t\).

Apply Lemma~\ref{lem:test} with this \(J\) and a sufficiently
small \(0<\varepsilon<c\). Set
\[
 H=\conv(V\cup J),\qquad
 Q_i=\bigcap_{f\in\mathrm{supp}\,\nu_i}\{x:f(x)\le b_i(f)\}.
\]
This convex hull is compact, since \(J\) is compact convex and
\(V\) is finite. We have \(r_H(P_j)\le r_J(P_j)\). Moreover
\[
           r_H(Q_i\cap tH)\le\frac{r_i+2\varepsilon}{c-\varepsilon}.
\]
Indeed a copy \(y+sH\subseteq Q_i\cap tH\) has \(y\in tH\)
because \(0\in H\). By \eqref{eq:center}, \(G_i(y)\ge-\varepsilon\).
Averaging the inequalities on the copy gives
\[
     r_i+\varepsilon\ge G_i(y)+s\,\mathbb E_{\nu_i}\sup_H f
          \ge-\varepsilon+s(c-\varepsilon).
\]
We can thus ensure
\(\sum_{i\le n}r_H(Q_i\cap tH)+\sum_j r_H(P_j)<t\).

\paragraph{Avoiding the remaining pieces.}
For \(S\subseteq X\) define
\[
 \mu(S)=\inf\left\{\sum_l r_H(E_l):
 S\subseteq\bigcup_l E_l,\ E_l\text{ closed convex},
                  \ \text{the cover countable}\right\}.
\]
This is a translation-invariant outer measure by concatenating
covers. Theorem~\ref{thm:weak} applied to the compact set \(tH\)
gives \(\mu(tH)=t\), since \(r_{tH}(E)=r_H(E)/t\).
Put \(R=\bigcup_jP_j\) and
\(S_0=tH\setminus(R\cup\bigcup_{i\le n}Q_i)\). The preceding
strict inequality gives \(\mu(S_0)>0\).

At stage \(k\) choose \(x_k\in S_{k-1}\) at which every relative
neighborhood has positive outer measure. This is possible by
countable subadditivity and second countability, since each set
lies in a translate of the norm-compact set \(tH\). Intersect
\(S_{k-1}\) with a ball around \(x_k\) of radius less than
\(\min(2^{-k},\delta_k/2)\) to obtain \(U_k\). Shrink this ball
so that for each \(Q_i\) and each of the first \(k\) polyhedra
present, some defining inequality is violated throughout \(U_k\)
by a uniform positive margin.

Choose \(m\ge k\) with \(\sum_{j>m}r_H(P_j)<\mu(U_k)\).
Let \(Y\) be the common kernel of the defining functionals of
every \(Q_i\), of the first \(m\) polyhedra present, and of
the separating functionals retained at earlier stages. By
Lemma~\ref{lem:tail} choose \(v_k\in u_k(K\cap Y)\) with
\(\dist(x_k+v_k,D_k)>\delta_k\).
The ball of radius \(\delta_k/2\) about \(x_k+v_k\) contains
\(U_k+v_k\) and is separated from \(D_k\) by a continuous
linear functional with a positive gap, by Hahn--Banach.
Retain this functional. The set
\[
             S_k=(U_k+v_k)\setminus R
\]
misses every \(Q_i\), preserves the earlier separations, and has
outer measure at least \(\mu(U_k)-\sum_{j>m}r_H(P_j)>0\).

Since \(S_k\subseteq tH+\sum_{l\le k}v_l\subseteq K\), for a finite list of \(D_k\), including the empty list, any
point of the last set now contradicts coverage. Otherwise
\(x_{k+1}\in U_k+v_k\) gives
\(\|x_{k+1}-x_k\|\le2^{-k}+u_k\).
The limit exists by completeness and belongs to \(K\), since
\(S_k\subseteq(t+\sum_{l\le k}u_l)K\).
Each fixed positive margin persists under later translations
and passage to the limit. Thus the limit lies outside every
piece, again a contradiction.
\end{proof}

The argument leaves open whether the lower bound for arbitrary
countable closed convex covers in Theorem~\ref{thm:sym} can be raised to \(2/3\).

\end{document}